\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=26mm,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\HH}{\mathrm H}
\newcommand{\PP}{\mathbf P}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\pos}[1]{[#1]_+}
\title{One cohomological degree detects stable Klein modules\\through restrictions over truncated rings}
\author{An Ju}
\date{January 2, 2027\\\small AI-generated mathematical manuscript; independently AI-checked, not human peer-reviewed}
\begin{document}
\maketitle
\begin{abstract}
Over any field of characteristic two, consider a module of dimension at most
$n$ for the Klein four-group. We recover every nonprojective indecomposable
multiplicity from cokernel dimensions of restriction in degree $2n$.
The tests use linear combinations of the two augmentation generators over
truncated local rings. They retain the original field of scalars on the
source. The curvature of the resulting sequences distinguishes primary
lengths from the two kinds of singular indices. With joint tests on two points we identify the exact ambiguity in any fixed positive degree. For ordinary restrictions
to the three subgroups, we also compute exactly what is lost, separating
the obstruction on each subgroup from the obstruction to simultaneous
lifting. The arguments use the classical module classification.
\end{abstract}

\section{The measurements}
Write $G=\langle g,h\rangle=C_2\times C_2$ and fix a field $k$ of
characteristic two. Put $X=g-1,\ Y=h-1$, so
$A=kG=k[X,Y]/(X^2,Y^2)$. All modules $M$ are finite dimensional over $k$.
For a closed point $p$ of $\PP^1_k$ and $e\ge1$, use the following triples:
\[
 (R,a,b)=
 \begin{cases}
 (k[t]/(f(t)^e),1,t)&p\text{ given by a monic irreducible } f
                       \text{ on }[1:t],\\
 (k[t]/(t^e),t,1)&p=\infty=[0:1].
 \end{cases}
\]
Set $w=\deg p$ (one at infinity), $d=we$. Map $B=R[z]/z^2$
to $A_R=R\otimes_k A$ by $z\mapsto D=aX+bY$. This is an augmented
$R$-algebra inclusion: $D$ together with $Y$ or $X$, respectively,
is a new pair of square-zero generators. In particular $A_R$ is free over $B$.
For $m\ge1$, measure
\begin{equation}\label{eq:measurement}
 F_m(p,e)=\dim_k\coker\left(
 \HH^m(G,M)\longrightarrow \Ext^m_B(R,R\otimes_k M)\right),
 \qquad F_m(p,0)=0 .
\end{equation}
Here $\HH^m(G,M)=\Ext^m_A(k,M)$. Extend each class by scalars and then
restrict. This is a $k$-linear map: we do \emph{not} take the $R$-span
of the image. We use the full target, not its invariants. These are
algebra restrictions, not in general restrictions to group subgroups.

\begin{theorem}[One-degree reconstruction]\label{thm:main}
Fix $n\ge1$ and $\dim_k M\le n$. In the single degree $m=2n$ the following
measurements determine $M$ up to adding or deleting projective summands:
\begin{enumerate}
\item At each closed point of degree $w\le n/2$, take
$1\le e\le\lfloor n/(2w)\rfloor+1$.
\item At $p_0=[1:0]$ take also $1\le e\le 3n+2$.
\end{enumerate}
Conversely these data are invariant under stable isomorphism.
With the actual dimension given they determine the isomorphism class.
Over a finite field the list is finite. Over an infinite field the first
instruction ranges over infinitely many points when $n\ge2$.
\end{theorem}

A reduced point alone cannot see the thickness of an elementary divisor.
Larger truncations separate the lengths. They also measure how much of a
polynomial section can be prescribed by one global class. These two effects
have opposite signs in a second difference.

\paragraph{Context.}
We use the classical list of indecomposables in \cite[Theorem 2.1]{CM}. For the connection between the Kronecker quiver,
line bundles, torsion sheaves and Klein modules see \cite[Section 5.1]{K},
especially Proposition 5.1.20.
For the three cyclic subgroups, compare the restriction types and relative
cohomology calculations of \cite{E}. Our ordinary restriction cokernels
are not relative cohomology groups. The operator $xX+yY$ and the line
bundles attached to syzygies are standard in the global operator approach;
see \cite[Sections 2--4]{BP}. The tensor resolution is standard as well
\cite[Theorem 1.1]{DP}. Our focus is the numerical inverse problem
for \eqref{eq:measurement}, not a new module classification, a new
global operator or a priority claim. In particular we take homology
\emph{after} reducing the complex modulo $f^e$; just restricting its
homology sheaf can miss a kernel.

\section{Evaluation and blocks}
Tensor the two augmented periodic resolutions for $C_2$ over $k$.
Each is exact since multiplication by its augmentation generator has
equal kernel and image in positive degrees. The tensor complex resolves
$k$ by the field K\"unneth formula. Its basis $E_{i,j}$ in degree $i+j$
has differential $XE_{i-1,j}+YE_{i,j-1}$, omitting negative indices.
Identify a cochain with a homogeneous $M$-valued polynomial
$u(x,y)=\sum_{i+j=m}u_{ij}x^iy^j$. Then
\[
 u\text{ is a cocycle}\quad\Longleftrightarrow\quad
 (xX+yY)u(x,y)=0 .
\]
The periodic resolution of $R$ over $B$ has differential $z$.
After base change, the comparison from this resolution to the restricted
tensor resolution sends its degree $m$ generator to
$\sum_{i+j=m}a^ib^j E_{i,j}$. It lifts the identity and the differential
formula verifies the chain equation, including over rings with nilpotents.
Thus the map in \eqref{eq:measurement} sends $u$ to $u(a,b)$ in
$\ker D/\im D$ on $R\otimes M$. Boundaries evaluate to boundaries.

\paragraph{Block notation.}
Besides the free indecomposable $A$, use the following form of the list
in \cite{CM}. Write each block as $U\oplus V$, with $X,Y$ acting by the
indicated pair of maps $U\to V$, both zero on $V$.
\begin{itemize}
\item $R_l$ for $l\ge0$: $[I_l\ 0],[0\ I_l]$ from dimension $l+1$
to $l$; $R_0=k$. Write $L_l$ for their transposes, $l\ge1$.
\item $S_{q,l}$ for $l\ge1$: for a finite point $q$ defined by $h_q$,
use $U=V=k[s]/(h_q^l)$ with pair $(s,1)$ acting by multiplication.
At infinity take $k[s]/s^l$ with pair $(1,s)$. The dimension of the
block is $2l\deg q$.
\end{itemize}
Here the label is the singular point of the pencil $xX+yY$. For instance
a nilpotent first matrix and identity second matrix give $q=[1:0]$.
The classification and Krull--Schmidt give unique multiplicities.

\begin{proposition}[Block formula]\label{prop:formula}
Write $\pos{r}=\max(0,r)$. The measurement is additive on direct sums.
In the notation above it is
\[
\begin{array}{c|c}
 M&F_m(p,e)\\ \hline
 A&0\\
 R_l&\pos{d-\pos{m-l+1}}\\
 L_l&\pos{d-(m+l+1)}\\
 S_{q,l}&\mathbf 1_{p=q}\,w\min(e,l).
\end{array}
\]
\end{proposition}
\begin{proof}
Additivity is immediate; a free summand restricts to a free $B$-module
after scalar extension, with zero positive cohomology by the periodic
complex. For the other blocks the local target splits into the kernel on
$U_R$ and the cokernel in $V_R$. All $V$-valued homogeneous polynomials
are cocycles. Evaluating scalar forms of degree $j\ge0$ has rank
$\min(j+1,d)$: on either chart they give all polynomials of degree at
most $j$ modulo a monic polynomial of degree $d$.

For $R_l$ the pencil is surjective locally, and its kernel is free
of rank one on
\[
 v_l(a,b)=(b^l,ab^{l-1},\ldots,a^l)^{\mathsf t}
\]
(with $v_0=1$). Indeed one of $a,b$ is a unit. Globally the adjacent
equations $x u_i=y u_{i+1}$ force the $U$ part to be $v_l(x,y)$
times a scalar form of degree $m-l$: successively $y^l$ divides $u_0$
since $x,y$ are coprime. Negative degrees give zero.
For $L_l$ the local map is split injective with quotient identified by
$v_l(a,b)^{\mathsf t}$, by transposing the split sequence. There is no
global polynomial kernel on $U$ by full column rank over $k(x,y)$.
Pairing $v_l(x,y)$ with arbitrary $V$-valued degree $m$ forms gives
all degree $m+l$ forms by the monomial basis. The rank calculation
now gives both singular rows.

For $S_{q,l}$ the polynomial kernel on $U$ is zero, since the determinant
is not identically zero. Off $q$ the matrix remains invertible over the
local ring. At $p=q$ the local map is multiplication by $s+t$ on
$R[s]/(h_q(s)^l)$, using $h_q(s)=s$ at infinity. Its cokernel is
$k[t]/(h_q(t)^{\min(e,l)})$. This quotient is reached by constant
vectors from $V$ multiplied by the $m$-th power of the chart coordinate
equal to one. The kernel has the same $k$-dimension as the cokernel,
but none of it is reached. This argument needs no separability.
\end{proof}

\section{Reading the multiplicities}
\begin{lemma}[Inversion]\label{lem:inversion}
Let $m=2n$ under the bound of Theorem~\ref{thm:main}. For fixed $p$ write
$F(e)=F_m(p,e)$ and set
$\delta F(e)=2F(e)-F(e-1)-F(e+1)$ for $e\ge1$.
For $l\ge1$ with $2wl\le n$ the multiplicity of $S_{p,l}$ is
$\delta F(l)/w$. At $p_0$, for $2l+1\le n$ the multiplicities of
$R_l$ and $L_l$ are respectively
\[
 -\delta F(m+1-l),\qquad -\delta F(m+1+l)
 \quad\text{(the second only for $l\ge1$).}
\]
\end{lemma}
\begin{proof}
For the first formula even the largest tested degree $w(l+1)$
in the three-term difference is at most $n$. Every singular index $j$
satisfies $2j+1\le n$, so $m+1-j>n$. Only the regular terms remain.
The inward second difference of $\min(e,j)$ is one at $j$ and zero
elsewhere for $e\ge1$. At $p_0$ all regular terms have become constant
by the lower neighbor of each singular threshold. The outward second
difference of $\pos{e-c}$ is one at $c$ and zero elsewhere. The
thresholds $m+1-j$ and $m+1+j$ are pairwise distinct with the zero
index counted only on the right. This proves the formulas.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
All required neighbors lie in the stated ranges or at zero.
The inversion gives all nonfree multiplicities. The algebra $A$ is
local, so the remaining projectives are free; knowing the total dimension
gives their multiplicity by division of the residual dimension by four.
The free row of the formula proves stable invariance.
\end{proof}

\paragraph{Why keep the nilpotents?}
At a fixed rational point $q$ compare $S_{q,2}\oplus S_{q,4}$
and $S_{q,3}^{\oplus2}$. Both have dimension twelve. All reduced-point
measurements agree in every positive degree. At $(p,e)=(q,3)$ their
defects are five and six. Even knowing all the separate and joint ranks for the three subgroups
below would not remove this ambiguity.

\section{Exactly what one arbitrary degree forgets}
We now allow simultaneous tests. For a finite effective divisor
$Z=\sum_p e_p p$, write $F_m(Z)$ for the cokernel dimension of the map
from the \emph{same} global source to the direct sum of the targets in
\eqref{eq:measurement}. Put $d=\sum_p e_p\deg p$. This is not in general
the sum of the cokernel dimensions. For $Z=0$ put $F_m(0)=0$.

\begin{theorem}[Single-degree ambiguity]\label{thm:joint}
Fix any $m\ge1$, without a dimension bound. The numbers $F_m(Z)$ for all
$Z$ recover exactly the following data:
\begin{enumerate}
\item all regular multiplicities and all $L_l$ multiplicities;
\item each $R_l$ multiplicity for $0\le l\le m$, and just the
\emph{total number} of $R_l$ summands with $l>m$.
\end{enumerate}
It suffices to use divisors supported on at most two points, one of
them rational in the two-point case.
\end{theorem}
\begin{proof}
The singular rows of Proposition~\ref{prop:formula} hold unchanged
with this total $d$. Indeed the kernel of joint scalar evaluation in
degree $j\ge0$ consists of forms divisible by the product of the
homogenized point polynomials to the indicated powers (use $x$ for
infinity). This follows by dehomogenizing on each chart and using
coprimality. The rank is therefore $\min(j+1,d)$, independently of
the support. The regular row still depends only on $e_q$, since
only the target at $q$ can be nonzero on $S_{q,l}$. The free row
is unchanged.

Fix a point $p$ of degree $w$ and choose a rational $q\ne p$.
For each $e\ge1$ compare two divisors of the same degree, adding a
large multiplicity $b$ at the auxiliary point. If $r_{p,l}$ counts
$S_{p,l}$, we get
\begin{equation}\label{eq:pad}
 F_m(ep+bq)-F_m((we+b)q)=w\sum_l r_{p,l}\min(e,l)
 \quad (b\gg0).
\end{equation}
All singular terms cancel and the regular contributions at $q$ have
saturated once $b$ is at least every length there. No uniform bound
is needed: the eventual value is determined by the data. Its inward
second differences in $e$, using zero at $e=0$, recover the $r_{p,l}$
after division by $w$.

On $Z=dp_0$ subtract the now known regular contribution, writing the
remainder as $H(d)$. Each right block of index $l>m$ contributes $d$;
all other terms vanish at $d=1$. Thus $H(1)$ counts this entire tail.
At positive indices the outward second differences recover the
remaining right and left multiplicities as in Lemma~\ref{lem:inversion},
at $m+1-l$ and $m+1+l$ respectively. Conversely the formulas only use
the listed data.
\end{proof}

\begin{corollary}
The joint measurements in degree $m$ separate stable types of modules
of dimension at most $n$ exactly for $n\le2m+4$. Among modules of the
\emph{same specified} dimension $n$ they separate isomorphism classes
exactly for $n\le2m+6$.
\end{corollary}
\begin{proof}
The first possible tail dimensions are $2m+3,2m+5,2m+7$.
Below $2m+5$ only the first size fits. At the threshold the first
two sizes already give indistinguishable blocks of different stable type.
For a known dimension below $2m+7$ there is at most one tail block,
and its two possible sizes differ modulo four, while free blocks cost
four. Thus the residual dimension determines it and the free count.
At $2m+7$ compare $R_{m+1}\oplus A$ with $R_{m+3}$; add identical
trivial summands to reach any larger dimension.
\end{proof}

\paragraph{Why joint tests at low degree?}
Over $\mathbf F_2$ let $Q=\PP^1(\mathbf F_2)$ and compare
\[
 R_{m+1}\oplus R_{m-1}\oplus\bigoplus_{q\in Q} S_{q,2}
 \quad\text{and}\quad
 R_m^{\oplus2}\oplus\bigoplus_{q\in Q} S_{q,1}^{\oplus2}.
\]
Their singular contributions differ by
$d-2\pos{d-1}+\pos{d-2}=\mathbf 1_{d=1}$.
At each rational point the regular difference is
$-\mathbf 1_{e_q=1}$. Thus all single-support tests agree at this
$m$, even over higher-degree points, but two distinct rational points
of multiplicity one give difference $-2$. This does not contradict
Theorem~\ref{thm:main}, which chooses the degree from a dimension bound.

\section{What the three actual subgroups see}
Label the three subgroups $P_i$ generated by $g,h,gh$ by
$i=[1:0],[0:1],[1:1]$, respectively. For $m\ge1$ take
\[
 \rho_i:\HH^m(G,M)\longrightarrow \HH^m(P_i,M)^G,\quad
 D_i(m)=\dim_k\coker\rho_i,\quad
 E(m)=\sum_i\rk\rho_i-\rk(\rho_i)_i ,
\]
where the last rank is that of the single map to the direct sum.
The image lies in the invariants by naturality and triviality of the
inner action on group cohomology. The joint cokernel dimension is
$\sum_i D_i(m)+E(m)$.

\begin{lemma}[Endpoint test]\label{lem:zigzag}
On the first axis, an invariant local class is represented by
$u_0\in\ker X$ with $Yu_0\in XM$. It lifts precisely when there are
$u_1,\ldots,u_m$ with $Xu_{j+1}=Yu_j$ for $0\le j<m$ and $Yu_m=0$.
For an eligible top vector on $R_l$, a nonzero last coordinate first
lifts at length $l$ (allowing length zero in the equations). On
$S_{[1:0],l}$ no nonzero top vector can terminate.
\end{lemma}
\begin{proof}
Use $\ker X/XM$ and expand the polynomial cocycle in increasing powers
of $y$. Any change $Xv$ in the representative can be realized by
adding the boundary of $x^{m-1}v$. On $R_l$ the first $l$ coordinates
vanish initially. Each step shifts the entries left by one, allowing
a free last entry. A nonzero last coordinate therefore needs at least
$l$ steps; inserting zeros suffices. On the indicated regular block
$Y$ is the identity from top to bottom, forcing all top entries to
vanish backwards from the endpoint.
\end{proof}

\begin{theorem}[Separate versus simultaneous lifting]\label{thm:three}
Let $a_l$ count $R_l$, and $c_i$ count $S_{i,l}$ with $l\ge2$.
Then
\[
 D_i(m)=c_i+\sum_{l>m} a_l,\qquad E(m)=2a_m+a_{m-1}.
\]
In particular the separate defects recover $c_i$ and $a_l$ for $l\ge2$;
the joint ranks also recover $a_1$ and $a_0$.
\end{theorem}
\begin{proof}
On the axes use ordinary evaluation. For $gh$ the augmentation generator
is $Xh+Y$, not just $X+Y$. The comparison sends the periodic generator to
$\sum_{a+b=m}h^aE_{a,b}$: taking the differential gives the required
factor $Xh+Y$. Free blocks have zero local target. On all remaining
blocks $XY=0$, so the target operator on the diagonal is $X+Y$.
The coefficient $h^a$ does not change the answer: on $R_l$ its
correction lands in $V$, which is a local boundary, and on the other
blocks every global cocycle is $V$-valued.

On $R_l$ each local quotient is one-dimensional and fixed since the
bottom is killed in the quotient. The three images are simultaneous
evaluations of a form of degree $m-l$. They vanish for $m<l$; otherwise
each is onto, and the joint rank is $\min(3,m-l+1)$. Indeed constants
give rank one, linear forms rank two, and in degree $j\ge2$ the forms
$x^j,y^j,x^{j-1}y$ already give rank three. This gives both contributions.
On $L_l$ each target is a fixed line from $V$, and the forms of degree
$m+l\ge2$ give joint surjectivity.

On $S_{q,l}$ only $q=i$ can contribute locally. There the bottom
quotient is a fixed line reached by restriction, and the top kernel is
a line generated by $h_q(s)^{l-1}$ in the chart notation used above.
The complementary generator acts by the identity map from top to
bottom after subtracting one (use $h$ at finite points and $g$ at
infinity). Its value on that kernel vanishes modulo $h_q(s)$ exactly
for $l\ge2$. Hence the invariant target contributes one missing
dimension precisely then. There is no joint rank loss on a block
supported at only one point. This proves the formulas. Taking tails
and differences gives $c_i$ and the $a_l$ for $l\ge2$, followed by
$a_1=E(2)-2a_2$ and $a_0=E(1)-2a_1$.
\end{proof}

\paragraph{Verification boundary.}
The accompanying Lean proofs cover the endpoint recursions and block
tests of Lemma~\ref{lem:zigzag} and the numerical inversion of
Lemma~\ref{lem:inversion} from the block formula, as well as selected arithmetic steps in Theorem~\ref{thm:joint}. They do not formalize
the resolutions, the module classification, the derivation of the block
formula or the full reconstruction theorem. Independent finite checks
use normalized group cochains for actual subgroups and linear equations
over truncated rings for the shifted tests. Neither replaces the proofs.

\paragraph{Method and reproducibility.}
OpenAI language models were used to develop arguments, draft the text,
search for references, perform independent AI checks and prepare the
Lean and Python tests. The
\href{https://github.com/JA20261201/MATH/tree/1adc2a0b3a228eb4197cec97c6275acdd08d8335/publications/2027-01-02/groups/RestrictionProfiles}{versioned verification package}
contains the scripts, Lean sources, test commands and expected output.
Its reference manuscript has the same mathematical text; this edition
adds the contributor name and this paragraph. Neither the finite checks
nor the selected formal proofs certify the full paper.

\end{document}